%% file: main.tex
\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,needspace}
\usepackage{xurl}
\usepackage[hidelinks]{hyperref}
\usepackage{aimr-frontmatter}
\ifdefined\pdfgentounicode\input{glyphtounicode}\pdfgentounicode=1\fi
\hypersetup{pdftitle={The cubic centering gap of a family of symmetric decagons},pdfauthor={Robert Barritz}}
\newtheorem{theorem}{Theorem}[section]
\numberwithin{equation}{section}
\PaperTitle{The cubic centering gap of a family of symmetric decagons}
\PaperAuthors{Robert Barritz}
\PaperPublicVersion{1}
\PaperEditionDate{9 November 2026}
\begin{document}
\PaperTitleBlock
\begin{abstract}
For the family \(K_h\) of origin-symmetric decagons from the finite-scale
centering-gap counterexample, we determine the gap between the unrestricted
and centered vertex indices through cubic order, conditional on the
specified hexagon and orientation results. The unrestricted minimum is
attained on a contact branch with one radial vertex on \(K_h\), after
optimizing the total radius. The resulting gap is
\(h^2/4+(53\sqrt2-46)h^3/32+O(h^4)\).
The separate provisional metric theorem in \cite{metric} identifies
\(h\) with the linear Banach--Mazur distance excess from the
affine-regular hexagon.
\end{abstract}
\PaperAssuranceStatus{The exact reduction and gap expansion are
provisional and use earlier results identified below. A written proof,
two AI reviews and finite exact computations support them.
Treating them as established requires further examination of the
continuous argument and its premises. No qualified human mathematical
examination or formal proof verification is documented.}

\section{The fixed-family problem}
For an origin-symmetric planar convex body \(K\), write
\(N_K(x)=\inf\{a>0:x\in aK\}\) for its gauge.
Its vertex index \(V(K)\) is the infimum of the sums of the
gauges of vertices of convex polygons enclosing \(K\). Write \(W(K)\) for the
same infimum over origin-centered quadrilaterals.
The earlier finite-scale example \cite{finite} proves a lower bound
for the gap on a family \(K_h\) by exhibiting an off-center enclosure.
Here we identify the actual unrestricted cost on that same family.

Localization puts each minimizing enclosure near a hexagon profile.
In the diagonal orientation the two star derivatives cancel, leaving
a linear cost for moving either radial vertex off its ray. That cost
absorbs any saving from a radial parameter below one. At fixed total
radius, monotonicity in \(QS\) then selects \(Q=1\) up to exchange.
The predecessor bounds separate the other orientations at first order.
At fixed total radius, the cost increases with the radial product
\(QS\) at order \(h^2\). The endpoint enclosure realizes the lower bound at its optimized radius,
and comparison with the optimized centered branch gives the expansion.

Use \(e_1=(1,0)\), \(e_2=(0,1)\) and
\(H=\operatorname{conv}\{\pm e_1,\pm e_2,\pm(1,1)\}\). Write
\[
 r=\sqrt2,\quad T=1+r,\quad G=2+r,\quad
 s_0=2-r,\quad B=T/2,\quad \tau=r-1,\quad C_*=3+2r.
\]
The family is \(K_h=\operatorname{conv}\{\pm e_1,\pm v,\pm e_2,\pm z,\pm w\}\),
with the following coordinates from \cite[(2.1)]{finite}.
\[
\begin{gathered}
 \gamma=G-9h,\quad
 v=(A,D),\quad A=\frac{1-h^2/(1-\gamma h)}{1+h},
 \quad D=1+h-\gamma hA,\\
 w=(-1+rh,\gamma rh),\qquad z=(-s,1-s+smh),\quad
 s=s_0+\frac54h,\qquad m=\gamma-1+\frac1s .
\end{gathered}
\]
The five facet forms, up to sign, are
\[
 n_0=(1,(1-A)/D),\quad n_1=((1-D)/A,1),\quad
 n_u=(-1+mh,1),\quad n_\ell,\quad n_4=(-1,1/\gamma),
\]
where \(n_\ell\) takes value one on \([z,w]\). The gauge is the maximum
over the ten signed forms. Write \(N=N_{K_h}\) when the body is fixed.
For two radial parameters \(Q,S\) with \(Z=Q+S\), define
\begin{equation}\label{eq:contact}
 \begin{split}
 p(Q,S)&=\frac{\bigl(AS[(A-D)Q-1],\,DQ[1+(A-D)S]\bigr)}{AQ+DS-1},\\
 P(Q,S)&=(p(Q,S),-Qv,-p(S,Q),Sv),\\
 F_h(Q,S)&=Z+n_u p(Q,S)+n_u p(S,Q).
 \end{split}
\end{equation}
The contact formulas come from \cite[\S3]{finite}.

\paragraph{Premises.}
Use the following two premises at the scope recorded in \cite[\S2]{nolinear}.
\begin{description}
\item[(H1)] \(V(H)=W(H)=C_*\), and genuine pentagons enclosing \(H\)
cost at least \(6\). See \cite[Theorem 1.1 and \S5]{hex}.
\item[(H2)] After cyclic labeling, every minimum enclosing quadrilateral
of \(H\) belongs to the three families \(R^j\overline P(Q,S)\),
\(j=0,1,2\), where \(R(x,y)=(x-y,x)\), \(Q+S=T\), \(Q,S\ge1\), and
\[
 \overline P(Q,S)=\bigl((T/r,S/r),(0,Q),(-T/r,-Q/r),(0,-S)\bigr).
\]
See \cite[Lemma 3.1]{oct}.
\end{description}
We also use the unrestricted orientation bounds from the proof of
\cite[Proposition 4.1]{nolinear}, with the precise interface in
Section~\ref{sec:orientations}. These premises and the family identities
come from the author's provisional AI-assisted preprints. In particular,
the value of \(V(H)\) in H1 corrects the equality \(V(H)=6\) asserted
by Bezdek and Litvak \cite[Remark 2 after Theorem 4.1]{bl}.

\begin{theorem}\label{thm:main}
Under the stated premises, for a fixed sufficiently small closed
interval \(I\) about \(T\) and all sufficiently small \(h>0\),
\[
 V(K_h)=\min_{Z\in I}F_h(1,Z-1),\qquad
 W(K_h)=\min_{Z\in I}F_h(Z/2,Z/2).
\]
The actual gap satisfies
\[
 W(K_h)-V(K_h)=\frac{h^2}{4}+\frac{53\sqrt2-46}{32}h^3+O(h^4).
\]
\end{theorem}

\input{argument.tex}

\Needspace{12\baselineskip}
\section{Scope, further extensions, and assurance}
\paragraph{Scope and further directions.}
The conclusion holds for this fixed family on an existential interval.
In the untranslated linear convention
\(\delta(K)=\inf\{\lambda-1:H\subset AK\subset\lambda H,\ A\in\mathrm{GL}_2(\mathbb R)\}\),
the separate metric theorem \cite[Theorem 1.1]{metric} gives
\(\delta(K_h)=h\). The expansion in Theorem~\ref{thm:main} therefore
has the same coefficients in the distance excess. The sharp cubic
coefficient over varying decagons remains open.

\paragraph{Research standard, status and verification.}
This provisional analytic candidate follows the author's own published
\emph{AI Assisted Mathematical Research Public Release Standard}
(AIM-R), version 2.6, editorial edition 2 \cite{aimr}, and its
organization and readability companion \cite{guide}. The written
proof supplies the continuous reduction. The exact computations check
identities and leading terms. The companion report maps the premises,
proof and review evidence to the two claims.

\paragraph{AI assistance and actual human assessment.}
The author directed the research and selected the target. Codex
developed the argument, prepared the checks and drafted the manuscript.
ChatGPT performed a briefed adversarial component review of the proof
note with prior project context visible and passed both claims
conditionally. Claude (Anthropic) reviewed the preceding manuscript
with a list of predecessor projects visible in memory and supported both
claims under the stated premises. In a separate session with memory off
and no prior project context visible, Claude audited the corrected
manuscript's exposition and disclosure. This edition incorporates
both reviews' required corrections. No qualified human mathematical
examination or formal proof verification is documented.

\paragraph{Tools and supporting material.}
The support ZIP contains the sources, exact replay and review record.
The companion Verification and Reproducibility Report is in its
\texttt{report/} directory.
\par\smallskip\noindent{\small
\nolinkurl{PLANAR_DECAGON_WITNESS_CUBIC_VERIFICATION_REPORT_V1_20261109.pdf}}.

\paragraph{Reuse and corrections.}
Original material is offered under CC0 1.0. Third-party material
retains its own terms. Corrections may be submitted at
\url{https://tally.so/r/XxVr7O}.

\Needspace{16\baselineskip}

\end{document}

%% file: argument.tex
\section{Attainment and localization}\label{sec:localization}

Use the localization argument of \cite[\S2]{nolinear}.
The trial cost tends to \(C_*<6\). Triangles and enclosures with at
least six actual vertices cost at least 6 for origin-symmetric bodies.
A common inball and outer radius give gauge convergence on bounded
sets and bounded lists of vertices of near-optimal enclosures.
Removing redundant limiting slots proves attainment. Every actual
vertex has gauge at least 1. If an actual minimizing list of at most
five vertices converges to a list with a redundant or merged slot at
\(h=0\), the surviving slots would enclose \(H\) at cost at most
\(C_*-1\), contradicting H1. A genuine limiting pentagon also
contradicts H1. Thus all minimizers for sufficiently small \(h\)
are genuine quadrilaterals and localize to H2. This applies to the
compact union of all profiles, including endpoints.

\section{Diagonal orientation: a lower bound on arbitrary enclosures}\label{sec:transverse}

Label an actual local quadrilateral \(p,q,b,t\) counterclockwise so
that \(q\) tends to \(-Q(1,1)\) and \(t\) to \(S(1,1)\).
The locally active forms at \(q\) are \(-n_0,-n_1\), where
\(n_0=(1,(1-A)/D)\) and \(n_1=((1-D)/A,1)\), and the opposite forms
are active at \(t\). All other forms have a strict limiting gap
uniformly along the compact profile. In particular \(n_u,n_\ell\)
tend to \((-1,1)\) and \(n_4\) tends to \((-1,1/G)\).
Put \(L_h=(1,1)/(A+D)\) and
\[
 Q=-L_hq,\quad S=L_ht,\quad \xi=(n_0-n_1)q,\quad
 \zeta=(n_0-n_1)t,\qquad
 c_h=\frac{AD}{(A+D)(A+D-1)}.
\]
Then \(q=-Qv+c_h\xi(1,-1)\), \(t=Sv+c_h\zeta(1,-1)\).
The two candidates for the gauge of \(q\) are
\(Q-A\xi/(A+D)\) and \(Q+D\xi/(A+D)\). Those for \(t\) are
\(S+A\zeta/(A+D)\) and \(S-D\zeta/(A+D)\).
On a fixed collar of the compact equality segment, take \(h\) small
enough that both weights lie in \([1/3,2/3]\). Then
\[
 N(q)+N(t)\ge Q+S+\tfrac13(|\xi|+|\zeta|),\qquad
 (1-Q)_+\le|\xi|,\quad (1-S)_+\le|\zeta|.
\]
The last two bounds use the upper gauge values \(Q+|\xi|\), \(S+|\zeta|\)
and the fact that the actual enclosing vertices have gauge at least 1.

The necessary side tests at \(-e_1,e_2\) are \(U(q,t)p\ge d(q,t)\)
componentwise, with
\[
 U(q,t)=\begin{pmatrix}q_y&-q_x-1\\1-t_y&t_x\end{pmatrix},
 \qquad d(q,t)=(-q_y,t_x)^\mathsf T.
\]
They follow by taking inward determinants along \([p,q]\) and
\([t,p]\). Write \(\pi(q,t)=U(q,t)^{-1}d(q,t)\).
For \(h=\xi=\zeta=0\) the determinant is \(1-Z\), \(Z=Q+S\).
The two weights representing \(n_u=(-1+mh,1)\) in the two rows
of \(U\) are \(1/(Z-1)\) at that limit. The weights stay positive and
the determinant stays nonzero on a common neighborhood of the compact
profile. Thus \(N(p)\ge n_u\pi(q,t)\).
Negate and cyclically relabel the quadrilateral to obtain
\(N(b)\ge n_u\pi(-t,-q)\). These are necessary cost bounds, with
no supporting-side assumption on the minimizing quadrilateral.

\paragraph{Cancellation of transverse derivatives.}
At \(h=\xi=\zeta=0\) write \(L=Z-1\) and \(a=(Q-S)/L\).
The sum of the coordinates of \(\pi(q,t)\) is \(a\). Differentiating
the two contact equations with \(Q,S\) fixed gives
\[
 d\bigl((-1,1)\pi(q,t)\bigr)
   =\frac{(1+a)\,d\xi+(1-a)\,d\zeta}{2L}.
\]
Indeed the row derivatives of \(U\) are
\(-\tfrac12(1,1)d\xi\) and \(\tfrac12(1,1)d\zeta\), and those of \(d\)
are \(d\xi/2,d\zeta/2\). The equal dual weights yield the formula.
For \(\pi(-t,-q)\), replace \(Q,S,\xi,\zeta\) by
\(S,Q,-\zeta,-\xi\); its contribution is the negative.
Thus both transverse derivatives of the summed star bound vanish
throughout the limiting segment, including its two endpoints.

Choose a common compact outer collar with both derivatives in absolute
value at most \(1/6\), using uniform continuity of the rational
expressions. In a smaller collar every segment resetting
\((\xi,\zeta)\) to \((0,0)\) remains in the outer collar. Integrating the
derivatives and adding the gauge penalty yields
\[
 \operatorname{cost}(p,q,b,t)
    \ge F_h(Q,S)+\tfrac16(|\xi|+|\zeta|).
\]
At reset, the two incidence equations give the stars in \eqref{eq:contact}. The value \(F_h\) here is a relaxed
lower function, which requires neither feasibility at reset nor
selection of \(n_u\) as the actual gauge at its stars.

\section{The endpoint at fixed total radius}\label{sec:endpoint}

At fixed \(Z\), use the product formula \cite[(5.1)]{finite}. Put
\(\ell=A-D\) and \(\theta=1-mh\). With \(\Pi=QS\), it reads
\begin{equation}\label{eq:product}
 F_h=Z+
 \frac{Z^2(\theta A^2+D^2)-Z(\theta A+D)
       +(A+D)Z\ell(D-\theta A)\Pi}
      {ADZ^2-(A+D)Z+1+\ell^2\Pi}.
\end{equation} Its denominator tends to \((Z-1)^2\)
uniformly on the closed \(Z\) interval and a bounded product interval
covering the raw products and \(Z-1\).
In that formula the coefficients of \(\Pi\) in numerator and denominator
are both \(O(h^2)\). Moreover
\(\partial_\Pi F_h=h^2 k_2(Z)+O(h^3)\), where direct expansion of
\eqref{eq:product} gives
\[
 k_2(Z)=\frac{2Z\bigl((1+2r)(Z-1)-2\bigr)}{(Z-1)^3},
 \qquad k_2(T)=T^2.
\]
Shrink \(I\) so that \(3T^2/4\le k_2(Z)\le5T^2/4\). The uniform
remainder then gives \(T^2h^2/2\le\partial_\Pi F_h\le2T^2h^2\)
throughout the product interval for small \(h>0\).

\paragraph{Absorbing a subunit radius.}
Now \(\Pi-(Z-1)=(Q-1)(S-1)\) and \(Z>2\).
If both radial parameters are at least 1, monotonicity gives
\(F_h(Q,S)\ge F_h(1,Z-1)\). If \(Q<1\), then \(S>1\), and the possible
decrease in \(F_h\) is at most \(2rT^2h^2(1-Q)\), since the collar
can be chosen with \(Q,S\le 1+r\).
The case \(S<1\) is the same with exchanged parameters. In both cases
the bounds on \((1-Q)_+\) and \((1-S)_+\) control this decrease.
For \(2rT^2h^2\le 1/12\) the remaining transverse penalty is at
least \((|\xi|+|\zeta|)/12\). Thus every actual quadrilateral
localizing to the diagonal orientation has
\[
 \operatorname{cost}(p,q,b,t)\ge F_h(1,Z-1).
\]
The bound is uniform in the relative rates of \(h\), radial drift and transverse drift.

\section{The two other orientations}\label{sec:orientations}

Delete the insertion pair from \(K_h\). The result is within
\(O(h^2)\) Hausdorff distance of
\[
 K_h^0=\operatorname{conv}\{\pm e_1,\pm e_2,
      \pm(1-h,1-Th),\pm(-1+rh,2Th)\},
\]
by the expansions of \(A=1-h+O(h^3)\), \(D=1-Th+(G+9)h^2+O(h^3)\), and \(Gr=2T\).
The common inball gives a dilation \(1+O(h^2)\) taking any enclosure of
\(K_h\) to one of \(K_h^0\) in the same limiting orientation.

Along a localizing sequence in orientation 0, the two stars of H2
have unique limiting unsigned gauge form \(x\), up to sign, because
their limiting positive representatives have coordinates
\((T/r,Q/r)\) or \((T/r,S/r)\). In orientation 1 their transforms
have unique limiting unsigned form \(y\). In both orientations the
perturbed old and new corresponding axis forms differ by \(O(h^2)\).
For the radial slots the directional estimate in \cite[\S4.2, (4.3)]{finite}
applies at all the limiting radial multipliers in \([1,r]\).
Here is the scope check. Near the \(e_2\) ray the potentially active
old forms are the old \(n_1,n_2\), with the second compared to the
new \(n_u\). The old \(n_1\) differs by \(O(h^2)\); the old \(n_2\)
and new \(n_u\) have equal \(y\)-coefficients and their \(x\)-coefficients
differ by \(O(h)\). Near the \(-e_1\) ray the old forms are
\(-n_0^0,n_2,(-1,1/G)\), compared respectively with
\(-n_0,n_\ell,(-1,1/(G-9h))\). The first difference is \(O(h^2)\).
For the second, both \(x\)-coefficients are \(-1+Gh+O(h^2)\),
using incidence at \(w\) and \((n_\ell)_y=1+O(h)\).
For the short form the difference is only \(O(h)\) in the
\(y\)-coefficient. Negation covers the opposite rays. Thus
\[
 N_{\rm old}(q)-N_{\rm new}(q)\le O(h^2)+O(h)|q_\perp|
\]
at both radial slots, with \(q_\perp\to0\). These comparisons use
bounded vertices and fixed limiting gaps for the omitted forms.
The rescaling also changes the old cost by \(O(h^2)\).
Consequently the old cost of the dilated enclosure is at most the
new cost plus \(o(h)\). No centeredness is used in this transfer.

Apply the unrestricted lower bounds in the proof of
\cite[Proposition 4.1]{nolinear} to the old enclosure with
\((\alpha,\beta,\gamma_{\rm split},\delta_{\rm split})=(-1,-T,r,2T)\)
in its normal form \cite[(13)]{nolinear}. Here \(0<r<2T\), so the
parameters lie in the strict generic cone. The two switching tests
are \(\delta_{\rm split}-B\gamma_{\rm split}=T(4-r)/2>0\) and
\(2\gamma_{\rm split}-\delta_{\rm split}=-2<0\). The coefficients are
\[
 \kappa_0=B[1-2T+2(2T-Br)]=BT,\qquad
 \kappa_1=B[-2+T+(2r-2T)]=B(r-3).
\]
In orientation 0, \cite[(18), (20)]{nolinear} bounds the cost for
arbitrary limiting \(Q,S\). In orientation 1, the full-cost clipping
in \cite[(21)--(22)]{nolinear} supplies the corresponding bound.
The argument for arbitrary radii in \cite[(11)--(12)]{nolinear}
combines with the orientation estimates to give lower bounds
\(C_*+\kappa_j h+o(h)\) along all localizing sequences. These estimates
apply to every localized actual quadrilateral, including the dilated
enclosure used here. The transfer preserves the
lower coefficients for the new body. The diagonal trial has first
coefficient \(-BT\), so the two gaps are \(C_*\) and \(1\).
No actual minimizing sequence can localize to either competitor. The
same exclusion applies to centered minimizers because their diagonal
trial also has first coefficient \(-BT\).

\section{Matching feasibility and scalar optimization}\label{sec:optimization}

For the analytic endpoint function \(E_h(Z)=F_h(1,Z-1)\), \cite[\S5]{finite} gives the same zeroth- and first-order terms as on the centered branch:
\[
 G_{\rm rad}(Z)=Z+\frac{2Z}{Z-1},\qquad
 f_1(Z)=\frac{Z[G-m_0(Z-1)]}{(Z-1)^2},\quad
 m_0=T+1/s_0.
\]
The expansion is uniform with two \(Z\) derivatives on \(I\).
Since \(G_{\rm rad}\) has its unique minimum at \(T\) and
\(G_{\rm rad}''(T)=r>0\), shrink \(I\) so the perturbed minimum is
unique, interior, and satisfies
\[
 Z_e=T+z_*h+O(h^2),\qquad z_*=-f_1'(T)/r=T^2/4.
\]
This follows by stationarity and the uniform positive curvature, or
the implicit function theorem. In particular \(E_h(Z_e)=E_h(Z_0)+O(h^4)\)
for \(Z_0=T+z_*h\).

At \(Q=1,S=Z_e-1\), the off-center contact polygon is genuine in the
limit and remains so. The four anchor incidences hold exactly.
The point \(-v\) is the second enclosing vertex and both adjacent
tests are exact; \(v\) lies on the radial segment since \(S>1\).
All other anchor tests have strict limiting slack. The insertion
tends to the interior of \([-e_1,e_2]\), whose endpoints touch
different sides with strict nonincident tests, so both insertion
points have strict limiting slack. The two potentially tight split
tests are precisely \(Q,S\le (G-9h)/((G-9h)A-D)\).
The first has fixed slack. The second has margin
\[
 \frac{\gamma}{\gamma A-D}-S
 =\frac{113-78r}{4}h+O(h^2)>0.
\]
The cap expansion follows from \cite[\S3]{finite}. These tests give
containment at \(Z_e\). The lower comparison in
Section~\ref{sec:endpoint} applies throughout \(I\).

For each star only \(n_u,n_\ell\) can tie at zero, and
\(n_u-n_\ell\) is a positive multiple of \((z_y,s)\) for small \(h>0\).
At the exchanged star the limiting comparison numerator has strict
positive sign. At the tied star, the numerator from \cite[\S3]{finite}
now has coefficient \(5T/4-\tau z_*+2-3r=3-2r>0\);
this is the same substitution as there with the short radial drift
set to zero. The \(O(h^2)\) error in \(Z_e\) does not affect that
coefficient. The denominator tends to \(r\). In the formula for
the multiplier of \((z_y,s)\) in \cite[\S3]{finite}, the numerator
has linear coefficient \(m_0-Tr=r/2\) and the denominator tends to
\(\tau\). Thus the multiplier is \(Gh/2+O(h^2)\). The resulting
gauge margin at the near-tied star is
\[
 (n_u-n_\ell)p(1,Z_e-1)=\frac{r-1}{2}h^2+O(h^3)>0.
\]
Thus \(n_u\) gives both actual star gauges (with a sign
change at the negated star), and the radial gauges equal \(Q,S\).
The constructed cost is exactly \(E_h(Z_e)\). Combined with Sections
\ref{sec:localization}--\ref{sec:orientations} this proves the asserted scalar formula for the actual \(V\).

For the centered problem, attainment follows from the common inball,
the trial cost bound and closure of the two opposite vertex pairs.
Its limiting minima are the centered members of H2. For a centered
quadrilateral in the diagonal orientation \(t=-q\), so \(Q=S=Z/2\).
The bound at the end of Section~\ref{sec:transverse} gives cost at least
\(F_h(Z/2,Z/2)\). \cite[\S3]{finite} supplies the feasible centered
contact construction at every \(Z\in I\). This proves
\(W(K_h)=\min_{Z\in I}F_h(Z/2,Z/2)\) without importing a separate
centered-minimum exclusion. The same uniform curvature and common
first-order term as above give its minimum at
\(T+z_*h+O(h^2)\), with value \(F_h(Z_0/2,Z_0/2)+O(h^4)\).

\section{The cubic term}\label{sec:cubic}

At fixed \(Z_0\) the center-to-endpoint product difference is
\((Z_0-2)^2/4=\tau^2/4+\tau z_*h/2+O(h^2)\).
The product-derivative identities in \cite[\S5.2]{finite} give, uniformly
between those products,
\[
 \partial_\Pi F_h
   =h^2 T^2+h^3(-35G/8-Gz_*)+O(h^4).
\]
The identities used here are \(k_2(T)=T^2\), \(k_2'(T)=-G\),
and \(k_3(T)=-35G/8\). Integration and \(T\tau=1\) give the coefficient
\[
 \frac{\tau^2}{4}(-35G/8-Gz_*)+\frac{T^2\tau z_*}{2}
      =\frac{53r-46}{32}
\]
after the quadratic term \(h^2/4\). The centered and endpoint costs each change by \(O(h^4)\) upon
reoptimization, by the separate curvature estimates in
Section~\ref{sec:optimization}. The gain over the older trial with
\(Q=1+h/8\) is \(T/8\) in the cubic coefficient. This proves
Theorem~\ref{thm:main}.